\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage[letterpaper,hmargin=1in,top=.86in,bottom=.93in]{geometry}
\usepackage{xcolor,needspace}
\definecolor{linkblue}{HTML}{174E83}
\usepackage[colorlinks,allcolors=linkblue,breaklinks=true]{hyperref}
\hypersetup{pdftitle={When unfair dice need at least four ways to make one sum},pdfauthor={twinheterodox}}
\pdftrailerid{}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newcommand{\Q}{\mathbb Q}

\DeclareMathOperator{\spanQ}{span_{\mathbb Q}}
\title{\bfseries\LARGE When unfair dice need at least four ways\\ to make one sum}
\author{twinheterodox\\[-1pt]\small Prepared with Codex}
\date{December 10, 2026}
\begin{document}
\maketitle

\begin{abstract}
Letac conjectured that two independent finite integer-valued dice with equally likely attainable sums must both be fair. We prove this when the dice use at most two and four distinct positive probabilities, respectively, and each sum has at most three representations. Under the same uniformity hypothesis, suppose only that the probabilities on the first die span at most two dimensions over \(\Q\). We prove that for every most likely label \(x\) and less likely label \(y\) on the second die, at least one of \(x+y\) and \(2y\) has a second unordered representation on two rolls of that die.
\end{abstract}

\section{How many ways can a total occur?}
Roll two independent dice and add the two numbers. Suppose that every total you can obtain has the same probability. Must the numbers on each die be equally likely? Letac asked this question for finite sets of integer labels, allowing gaps of any size~\cite{ghidelli}. A label means a distinct integer outcome. If several faces carry the same integer, we combine their probabilities. A die is \emph{fair} if all its supported labels are equally likely.

One representation of a total is a pair of labels, one from each die, adding to that total. The smallest total has just one representation. If both dice are fair, every label pair has the same probability, so a total with even two representations would be too likely. With unfair dice, several less likely pairs might supply exactly the probability of one most likely pair.

If every total has at most two representations, our earlier theorem proves fairness when the first die uses at most two distinct positive probabilities, with no restriction on the second die~\cite[Theorem~3]{values}. Long raised that bound on the first die to three~\cite[\S5]{LongTwo}. He also proved fairness for up to two probabilities on the first die and three on the second, however many pairs give a total~\cite[\S3 and Appendix~A]{Long}. We allow a third representation per total and prove fairness for up to two probabilities on the first die and four on the second.

\begin{theorem}\label{thm:four}
Let \(X,Y\) be independent dice with finite integer supports. Suppose \(X\) assigns at most two distinct positive probabilities to its labels and \(Y\) at most four. If \(X+Y\) is uniform on its support and every total has at most three representations, both dice must be fair.
\end{theorem}

Either die may have arbitrarily many labels. If the dice in this range are unfair and their attainable sums are equally likely, at least one total must occur in four or more ways. The proof uses a simple exchange. If \(i+j=i'+j'\), then \(i-j'=i'-j\). Counting these ties by the probabilities of the four labels gives a constraint even when a difference has arbitrarily many representations.

Our second result starts with a different observation. Imagine that we know the labels and probabilities on the \emph{second} die, before we even choose its partner. Roll that die twice. Now count unordered pairs, so \((x,y)\) and \((y,x)\) give one way to make \(x+y\). A label may be used twice.

\Needspace{9\baselineskip}
\begin{theorem}\label{thm:double}
Let \(X,Y\) be independent finite integer-valued dice and suppose \(X+Y\) is uniform on its support. If the positive probabilities of \(X\) span a vector space of dimension at most two over \(\Q\), the following statements hold.
\begin{enumerate}
\item If \(x\) is a most likely label of \(Y\) and \(y\) is less likely, then either \(x+y\) or \(2y\) has a second unordered representation on two rolls of \(Y\).
\item If \(x,y\) are distinct labels of \(Y\) and each of \(2x,x+y,2y\) has a unique unordered representation on two rolls of \(Y\), then \(\Pr(Y=x)/\Pr(Y=y)\) is rational.
\end{enumerate}
\end{theorem}

In particular the theorem applies to \emph{every} partner with at most two probability values. For example, give \(Y\) the labels
\[
 \{0,1,2,3,4\}\ \cup\ \{20,21\}\ \cup\ \{80,81,\ldots,86\}.
\]
Only \(20+21\) gives 41, and only \(21+21\) gives 42. If label 20 is most likely and 21 is less likely, no independent partner using at most two probabilities can give equally likely totals. Every other label probability can vary subject to those two conditions. Section~\ref{sec:rolls} proves the same obstruction for two outer intervals of any length. Section~\ref{sec:classes} gives a related test using only the partition of the second die's labels into classes of equal probability.

Krasner and Ranulac proved fairness when the attainable sums are consecutive~\cite{kr}. Ghidelli studied the equivalent factorization problem for polynomials with coefficients zero or one~\cite{ghidelli}. Yu gives criteria using gaps and reflections in the support of either factor~\cite{Yu}. Our earlier work proves fairness if both dice use at most two positive probabilities~\cite{values}.

Long's trace argument~\cite[\S3]{LongTwo} and our earlier paper~\cite[Theorem~1]{real} show that the dice must be fair whenever all probabilities on either die are totally real. For Theorem~\ref{thm:double} we use that fact and compare the different conjugates of the second die's generating polynomial. The unrestricted two-versus-four case remains open.

\section{From probabilities to polynomials}
Translate the smallest label of each die to zero. Divide each probability by the largest probability on its own die and call the quotient its \emph{weight}. A label of weight 1 is most likely. Write \(A(z)\) and \(B(z)\) for the polynomials in which the coefficient of \(z^j\) is the weight at label \(j\), or zero if the label is absent. The coefficient of \(z^n\) in \(AB\) is \(\sum_{i+j=n}A_iB_j\), where \(A_i,B_j\) are the label weights. Thus multiplication adds the weights of all representations of each total.

\begin{lemma}\label{lem:normalize}
If the attainable sums are equally likely, \(A\) and \(B\) are monic with constant coefficient 1 and \(C=AB\) has coefficients in \(\{0,1\}\). All weights are algebraic integers. Each die's weights generate the same field over \(\Q\). If one die is fair, so is the other. Otherwise the first index with weight strictly between 0 and 1 is the same on both dice, and the two weights at this index sum to 1.
\end{lemma}
\begin{proof}
The probability of the least total is \(\Pr(X=0)\Pr(Y=0)\). Pairing any first-die label with 0 on the second bounds its probability by \(\Pr(X=0)\), and likewise on the other die. The greatest total also has just one representation and has the same probability as the least. Both greatest labels therefore achieve their die's maximum as well. Dividing by the probability of the least total gives the claimed coefficients of \(C\).

Every root of either monic factor is a root of the monic integer polynomial \(C\). The coefficients of both factors are consequently algebraic integers. Successive comparison of coefficients at zero in \(AB=C\) expresses each coefficient of \(B\) in the field generated by those of \(A\), and the reverse division gives equality. If one die is fair, this field is rational. Every positive weight is then an integer at most 1. Finally let \(f\) be the first fractional index on either die. In the coefficient of \(z^f\), all contributions involving two positive indices are integers. A single fractional endpoint contribution cannot bring the total to 1. Hence both endpoint contributions are fractional and together account for the entire coefficient.
\end{proof}

\section{What two rolls of the same die reveal}\label{sec:rolls}
We prove Theorem~\ref{thm:double} before the finite enumeration in Theorem~\ref{thm:four}. Its argument also explains how a statement about \(B\) alone can follow from \(AB=C\).

Assume at least one die is unfair. Dividing all probabilities of \(X\) by its maximum preserves the dimension of their rational span and puts 1 in that span. In dimension one, Lemma~\ref{lem:normalize} would make every positive weight 1. In dimension two choose an irrational weight \(a\) and write
\[
 A=U+aF,\qquad U,F\in\Q[z],\qquad U(0)=1,\quad F(0)=0,\quad F\ne0 .
\]
When \(X\) has just two weights, \(U\) and \(F\) record the labels of weights 1 and \(a\). The general argument only needs their rational coefficients. The common coefficient field is \(K=\Q(a)\). Its degree \(d\) is at least three. Indeed, every real quadratic field is totally real, and the probabilities themselves belong to \(K\) by division by the sum of the weights. The totally real fairness theorem~\cite{LongTwo,real} excludes both degrees one and two.

Let \(a_1,\ldots,a_d\) be the distinct conjugates of \(a\) and \(B_i\) the corresponding conjugates of \(B\). The reciprocal \(1/B_i=U/C+a_iF/C\) is affine in \(a_i\). Subtracting two such reciprocals and clearing their denominators gives
\[
 B_i-B_j=(a_j-a_i)\frac{F}{C}B_i B_j.
\]
The three differences around a triangle add to zero. Cancelling their common factor gives, for every triple of indices,
\begin{equation}
 (a_j-a_i)B_iB_j+(a_k-a_j)B_jB_k+(a_i-a_k)B_kB_i=0 .
 \label{eq:triangle}
\end{equation}
Its coefficients group pairs of labels of the \emph{same} die by their sum. A unique representation therefore lets us read off an identity for one or two weights.

\begin{proof}[Proof of Theorem~\ref{thm:double}]
When both dice are fair the conclusions are immediate. Otherwise, let \(w\) be the weight at \(y\) and \(w_i\) its conjugates. First give \(x\) weight 1. If \(x+y\) has only the pair \(\{x,y\}\), its coefficient in \(B_iB_j\) is \(w_i+w_j\). Equation~\eqref{eq:triangle} at this degree says
\[
 (a_j-a_k)w_i+(a_k-a_i)w_j+(a_i-a_j)w_k=0.
\]
Thus all points \((a_i,w_i)\) lie on one line. Writing \(w=r(a)\) for the rational polynomial \(r\) of degree less than \(d\), we see that \(r\) agrees with an affine polynomial at \(d\) distinct points. Hence \(r\) itself is affine and \(w\in\Q+\Q a\).

If \(2y\) has only the pair \(\{y,y\}\), its coefficient is \(w_iw_j\). Divide the resulting identity by \(w_iw_jw_k\), which is nonzero. The same collinearity now gives \(1/w\in\Q+\Q a\). If both totals had unique representations, the two affine polynomials giving \(w\) and \(1/w\) would have product 1 at \(a\). As \(d\ge3\), their product would be identically 1. Both would be constant. A positive rational weight is an algebraic integer at most 1, so \(w=1\), contrary to the choice of \(y\). This proves the first assertion.

For the second, write \(u,w\) for the two weights. Uniqueness at the doubles gives \(1/u=\ell(a)\) and \(1/w=k(a)\) for rational affine polynomials \(\ell,k\). Take the coefficients of~\eqref{eq:triangle} at \(2x,x+y,2y\) with respective multipliers \(1,s,s^2\), where \(s\) is positive rational. In the \(ij\) term this gives \((u_i+s w_i)(u_j+s w_j)\). Each factor is nonzero because it is a conjugate of the positive number \(u+s w\). Dividing as before shows that \(1/(u+s w)=h_s(a)\) for a rational affine \(h_s\). Therefore
\[
 \ell k=(k+s\ell)h_s
\]
as polynomials, since this equality holds at \(a\) and both sides have degree at most two. If \(k,\ell\) were linearly independent, they would be coprime. For all but at most one positive \(s\), \(k+s\ell\) would be nonconstant and coprime to \(k\ell\), which the identity precludes. Thus \(k,\ell\) are proportional and \(u/w\) is rational.
\end{proof}

The first assertion excludes whole families of supports. For nonnegative integers \(L,R\) and an integer \(M>L+1\), take
\[
 [0,L],\qquad \{M,M+1\},\qquad [4M,4M+R].
\]
A pair from the first interval sums to at most \(2L\), and pairing it with the middle block gives at most \(M+L+1<2M\). A pair meeting the last interval has total at least \(4M\). Thus \(2M+1\) and \(2M+2\) each have only their middle-block representation. If \(M\) is most likely and \(M+1\) is less likely, the theorem applies regardless of the number of labels in the outer intervals.

\section{Counting pairs in the probability classes}\label{sec:classes}
Suppose we know which labels on the second die are equally likely, but do not know the probabilities themselves. Write \(T_1,\ldots,T_m\) for its nonempty probability classes and
\[
 V_j(z)=\sum_{v\in T_j}z^v .
\]
A coefficient of \(V_iV_j\) counts the ways to make a total using the indicated classes, taking the first label from \(T_i\) and the second from \(T_j\). The following test involves only these counts.

\begin{theorem}\label{thm:products}
Suppose \(X+Y\) is uniform, one of the dice is unfair, and the positive probabilities of \(X\) span a rational vector space of dimension at most two. Let \(d=[\Q(a):\Q]\), for an irrational normalized weight \(a\) of \(X\). Among the \(m(m+1)/2\) products \(V_iV_j\), \(i\le j\), there are at least \((d-1)(d-2)/2\) linearly independent rational relations. One relation is a quadratic form of rank three in the \(m\) class variables. In particular, if the products are linearly independent, no such unfair dice exist.
\end{theorem}
For a first die with two weights, Long~\cite[\S3]{Long} showed that the coefficients of \(B\) span \(\Q(a)\). Theorem~\ref{thm:products} allows every first die whose weights span at most two dimensions and counts the relations obtained after multiplying pairs of class polynomials.

Here a quadratic relation is a homogeneous quadratic polynomial \(q\) with rational coefficients for which \(q(V_1,\ldots,V_m)=0\). Its rank is the rank of its symmetric matrix over \(\Q\).

\begin{proof}
Retain \(A=U+aF\) and \(C=AB\) from Section~\ref{sec:rolls}. The ratio \(t=U/F\) is nonconstant since \(U(0)=1\) and \(F(0)=0\). Let \(m_a(X)\) be the monic minimal polynomial of \(a\). To recover the coefficients of \(B\) in the basis \(1,a,\ldots,a^{d-1}\), write
\[
 B=H\,\frac{m_a(-t)-m_a(a)}{t+a},
 \qquad H=\frac{C}{F\,m_a(-t)} .
\]
In the divided difference \((m_a(-t)-m_a(X))/(t+X)\), the coefficient of \(X^j\) has degree \(d-1-j\) in \(t\), with nonzero leading coefficient. This follows by first dividing the top-degree part \((-t)^d-X^d\), then observing that each remaining term has smaller total degree. The powers \(1,a,\ldots,a^{d-1}\) remain independent over \(\Q(z)\), since clearing denominators in any relation and comparing powers of \(z\) gives rational relations among the powers of \(a\). Thus this expansion gives the same coordinates as \(B=\sum_j w_jV_j\). Their successive degrees in \(t\) give a triangular change of basis, so the \(d\) coordinate polynomials of \(B\) span
\[
 W=H\spanQ\{1,t,\ldots,t^{d-1}\}.
\]
They really are polynomials in \(z\). Indeed, writing \(B=\sum_j w_jV_j\) and expanding the weights \(w_j\) in the power basis expresses each coordinate as a rational linear combination of the \(V_j\).

As \(t\) is nonconstant, its distinct powers are linearly independent over \(\Q\). Products of two members of \(W\) therefore span a space of dimension \(2d-1\), namely \(H^2\spanQ\{1,t,\ldots,t^{2d-2}\}\). The space of formal symmetric products of a basis of \(W\) has dimension \(d(d+1)/2\). Subtracting gives the claimed number of relations. They remain independent in the full class space because the \(V_j\) have disjoint supports and a basis of \(W\) extends to a basis of their span. Finally \(d\ge3\), and \(H,tH,t^2H\) are independent. In these three coordinates the relation \(H(t^2H)=(tH)^2\) has the form \(XZ-Y^2=0\), of rank three.
\end{proof}

For a cubic field the relation can be written down directly. If \(a^3+p a^2+q a+r=0\) and \(B=B_0+aB_1+a^2B_2\), the two nonrational coefficients in \((t+a)B=C/F\) give
\[
 B_2(B_0+pB_1-qB_2)=B_1^2 .
\]
Here is a case in which Theorem~\ref{thm:double} leaves every choice of probabilities open. Give the second die the labels
\[
 \{0,10,11,12,13,14,15,40\}.
\]
Give \(11,12,14\) three distinct probabilities below the common maximum of the other labels. Each less likely label has a double with another representation.
\[
 2\cdot11=10+12,\qquad 2\cdot12=11+13,\qquad 2\cdot14=13+15 .
\]
Thus part~1 of Theorem~\ref{thm:double} is satisfied, and part~2 can compare only labels already known to be equally likely.

Now take the least label in each probability class, namely \(0,11,12,14\). Their ten pair sums with repetition are
\[
 0,\ 11,\ 12,\ 14,\ 22,\ 23,\ 24,\ 25,\ 26,\ 28 .
\]
These are the lowest exponents in the ten class products \(V_iV_j\). In a putative rational relation, consider the products having nonzero coefficients. The one with the smallest exponent contributes alone at that degree. Theorem~\ref{thm:products} therefore excludes every independent partner whose probabilities span at most two dimensions over \(\Q\). The same exclusion holds whenever the second die has at least two probability classes and the unordered pair sums of their least labels, including doubles, are all distinct. Adding labels above the minimum of each class preserves the obstruction.

\section{When each sum has at most three representations}
\label{sec:finite}

To prove Theorem~\ref{thm:four}, we keep track of the \emph{types} of
the pairs giving each sum. A type specifies the weight class of the
first label and that of the second. Two types can have equal numerical
weight and still behave differently when we interchange their second
labels. This distinction will let us compare all sums with all
differences. Throughout the proof only the sums have a bound on their
number of representations.

\subsection{The possible coefficient fields}

Use the normalization of Lemma~\ref{lem:normalize}. The weight
polynomials \(A,B\) have constant and leading coefficients~\(1\),
and \(C=AB\) has coefficients in \(\{0,1\}\). Suppose that a die is
unfair. By the first fractional index in that lemma, both dice have a
weight strictly between \(0\) and~\(1\). Write \(A=U+aF\), where
\(0<a<1\). Here and below, the \emph{mask} of a weight is the
polynomial whose coefficient is \(1\) at each label of that weight
and \(0\) elsewhere. Thus \(U,F\) are nonzero masks with disjoint
supports, \(U(0)=1\), and \(f\), the least exponent of \(F\), is
positive. The second die has weight \(b=1-a\) at \(f\).

Let \(m\) be the number of distinct positive weights on the second die.
Following Long~\cite[\S3]{Long}, formal division in the label variable
\(z\) gives
\begin{equation}\label{eq:four-series}
 B=\frac{C}{U}\sum_{k\ge0}(-a)^k\left(\frac{F}{U}\right)^k .
\end{equation}
In degree \(jf\) the coefficient on the right is a polynomial in
\(a\) of degree \(j\), with leading coefficient \((-1)^j\). Indeed,
the term \(k=j\) first contributes there and \(C(0)=U(0)=1\).
In particular all coefficients belong to \(\mathbb Q(a)\). If
\(D=[\mathbb Q(a):\mathbb Q]\), the entries in degrees
\(f,2f,\ldots,(D-1)f\) are mutually distinct and different from
\(0,1\), since any equality would give a nonzero relation of degree
less than \(D\). Together with the unit weight they give \(D\le m\le4\).

A totally real field forces fairness~\cite[\S2]{Long}. Equivalently
one can apply~\cite[Theorem~1]{real} to the first die's probabilities,
which are its weights divided by \(A(1)\). This excludes degrees one
and two, and any totally real field of higher degree. The remaining
pairs \((m,D)\) are \((3,3),(4,3),(4,4)\). Long excludes the first
and last even without the bound on representations~\cite[\S3 and
Appendices A, D--G]{Long}. The new case is \((4,3)\). We give one
crossing argument for all three cases under our bound of three.

Denote the fractional masks of \(B\) by \(G,H,J\) and its unit
mask by \(V\). With four weights the table of types is
\[
 \begin{array}{c|cccc}
       & V & G & H & J\\ \hline
   U   & 1 & b & c & d\\
   F   & a & ab& ac& ad .
 \end{array}
\]
With three weights omit the last column. Every cell occurs, since
each of its two masks is nonempty. For a
fixed attainable sum call its multiset of cell types a \emph{sum
row}. Its entries have total weight~\(1\), so \(UV\) always occupies
a row by itself.

\subsection{Enumerating the possible weight tables}

Name the new weights in order of their first occurrences, \(c\) and,
if present, \(d\). At the first label of weight \(c\), pair that label with
the unit at zero on the first die. All other pairs giving this sum
use earlier second-die labels. There must be one or two other
pairs. Consequently \(c\) is \(1\) minus one or two terms drawn,
with repetition, from \(b,a,ab\). At the first label of weight \(d\)
the same rule permits \(c,ac\) as well. For example, subtracting
\(ab\) alone gives \(c=1-a+a^2\). This construction works at any
distance between successive new weights.

Carry out this construction with an indeterminate \(T\) in place
of \(a\) and with \(b=1-T\). Discard a new weight if it is identically
\(0,1\) or equal to an earlier second-die weight. For each of the
seven ordered choices for \(c\), or 106 for \(c,d\), form the residual polynomials
\[
       1-\sum_{h=1}^{k} w_h(T),\qquad
       1\le k\le3,\qquad
       w_h\in\{b,c,d,T,Tb,Tc,Td\}.
\]
When \(m=3\) omit \(d,Td\). At least one actual nonunit row gives a nonzero residual in
\(\mathbb Q[T]\). Otherwise preserve the actual label positions and
substitute \(T\) in both dice. Their product in
\(\mathbb Q[z][T]\) would still be \(C(z)\). Since \(U+TF\) has
degree one in \(T\) and the second factor is nonzero, their product
has positive degree in \(T\). This proves that the
minimal polynomial of \(a\) divides at least one of the nonzero residuals.

The residuals have degree at most four. Factor them over \(\mathbb Q\)
and keep the monic irreducible factors of degrees \(3\le D\le m\)
with integer coefficients and at least one nonreal root. For each real
root \(a\in(0,1)\), reduce the proposed weights modulo the factor.
Keep them if all \(m-1\) fractional weights are distinct and in \((0,1)\).
Distinctness is an exact coefficient test. Rational isolating intervals
for the real roots decide the inequalities. Tables that differ only
by interchanging \(c,d\) are identified. For each table we list
every multiset of up to three nonunit cells whose coordinates sum to
those of \(1\), and adjoin the unit singleton.

Two necessary tests shorten the list. First, every cell must occur in
a listed row. Second, by~\eqref{eq:four-series} every coefficient
before \(2f\) is affine in \(a\), whereas the coefficient of \(B\)
at \(2f\) has \(a^2\)-coordinate \(+1\) in the power basis.
It must therefore be one of the new weights \(c\) or \(d\). The sum at \(2f\) contains the
unit times this weight and also \(ab\) from the labels \((f,f)\).
This is its only fractional-by-fractional pair, because the first
fractional label on each die is \(f\). Any further cell must be \(FV\)
or unit times an earlier affine fractional weight. It suffices to
require a row with these properties, allowing every affine
fractional weight as a possible earlier weight.

The table counts admissible real roots separately. Its last two columns
apply the cell and \(2f\) tests in that order.
\begin{center}
\begin{tabular}{@{}ccrrr@{}}
\toprule
Weights on \(Y\) & Field degree & Admissible tables & All cells occur & Row at \(2f\)\\
\midrule
3 & 3 & 9 & 9 & 9\\
4 & 3 & 159 & 75 & 66\\
4 & 4 & 75 & 75 & 75\\
\bottomrule
\end{tabular}
\end{center}
All verification files named here are in the \texttt{checks/} directory
of the archive linked in Section~\ref{sec:verification}.
For the four-weight cubic case, \path{row_alphabets.py} records the 66
surviving tables and their rows in \path{three-representations.json}.
The independent implementation \path{cubic_check.py}
recovers the same tables and rows using the rational root theorem.
A quartic with a cubic divisor has a rational linear factor, and a
cubic is reducible over \(\mathbb Q\) precisely when it has a
rational root. The separate verifier \path{independent_crossings.py}
enumerates all three lines of the table.

\subsection{A crossing identity and a worked certificate}

For a sum row record its \(2m\) cell counts and the counts of all
\(\binom{2m+1}{2}\) unordered pairs of types of distinct
representations. If a type occurs \(n\) times, its pair with itself
is counted \(\binom n2\) times. Write \(\Phi_+\) for this vector.
A \emph{difference row} consists of the pairs giving one fixed
difference of labels. Record its cell counts as before, but for each
pair statistic exchange the two second-die labels. Thus types
\((i,j),(k,l)\) in a difference row contribute to the coordinate for
\((i,l),(k,j)\). Call this vector \(\Phi_-\).

Summing over the rows gives the following identity in all 44 coordinates
when \(m=4\), or all 27 when \(m=3\).
\begin{equation}\label{eq:four-cross}
       \sum_{\text{sum rows}}\Phi_+
          =\sum_{\text{difference rows}}\Phi_- .
\end{equation}
Each side counts every single representation once. For two distinct
representations the equivalence
\(x-y=x'-y'\ \Longleftrightarrow\ x+y'=x'+y\)
defines a bijection on unordered pairs. We used this exchange to
count ties without distinguishing types in~\cite[\S5, proof of (8)]{values}.
Here the identity holds for every pair of types separately. For instance, two
representations of types \(UH,FG\) on the sum side become \(UG,FH\)
on the difference side.

Here is an entire certificate for one of the 66 tables. Let \(a\)
satisfy \(a^3+2a^2+2a-2=0\), put \(c=-1+2a+a^2\) and \(d=a^2\).
Reducing sums of up to three weights gives exactly the nonunit rows
\[
 \{UG,FV\},\quad \{UG,UJ,FG\},\quad
 \{UH,UJ,FJ\},\quad \{UH,FG,FH\}.
\]
Count the pairs of types \(\{UH,FG\}\) and \(\{UH,FH\}\) together.
On the sum side only the last row contains \(FH\). Each occurrence
of that row contributes one \(FH\) and two counted pairs.
On the difference side the counted pairs have types
\(\{UG,FH\}\) or \(\{UH,FH\}\) before the exchange. If a difference
row contained two representations drawn from \(UG,UH\), they would
cross back to two drawn from the same cells in a sum row. The
displayed list contains no such pair. Hence at most one such pair is
counted per \(FH\) on the difference side. The total number of \(FH\)
representations is positive and the same on both sides. This
contradicts~\eqref{eq:four-cross}.

\subsection{Verifying the separating inequalities}

For the general check, take one integer coefficient in \(y\) for each
coordinate of \(\Phi_+\). On each sum row require
\begin{equation}\label{eq:four-cert}
                 y\cdot\Phi_+ \ \ge\ w\cdot R ,
                 \qquad w\ge0,\quad w\ne0 .
\end{equation}
The first \(2m\) entries of \(R\) are the cell counts. Its next entry
counts the pair \(\{UG,FV\}\), which occurs at sum \(f\).
Thus every entry has positive total when summed over all sum rows.
One exceptional four-weight table uses one more entry, the \(UG\) count minus the
\(FG\) count, whose positive total is proved below. Inequality
\eqref{eq:four-cert} therefore gives a strictly positive total
\(y\)-value. To contradict~\eqref{eq:four-cross} we require
\(y\cdot\Phi_-\le0\) on every possible difference row.

We describe how to check this last condition even when a difference
has arbitrarily many representations. List the unordered cell pairs
appearing in the allowed sum rows. A difference support is a subset
of the \(2m\) cells. Retain a subset only if every two of its
different cells cross to a listed pair. A cell may repeat only if
its doublet is listed. These tests retain the support and
multiplicities of every actual difference row.

On one retained support the quantity \(D(n)=y\cdot\Phi_-(n)\) is a
quadratic polynomial in the cell multiplicities \(n_i\). Its terms
come from \(n_i\), \(n_i n_j\) for \(i\ne j\), and \(\binom{n_i}{2}\).
For every repeatable cell split the cases \(n_i=1\) and \(n_i\ge2\).
In one resulting region take \(n\) to be its lower corner and write
the remaining counts as \(n+h\), where \(h_i\ge0\) is integral and
only unbounded coordinates can increase. If \(\Delta_i D(n)\) denotes
\(D(n+e_i)-D(n)\), then
\begin{align*}
 D(n+h)={}&D(n)+\sum_i h_i\Delta_iD(n)\\
          &+\sum_i\binom{h_i}{2}\Delta_i^2D
                     +\sum_{i<j}h_i h_j\Delta_i\Delta_jD .
\end{align*}
It is enough to check nonpositivity of the base value and of all
the displayed differences in the unbounded coordinates. There are
finitely many such integer checks. A certificate that works on the
whole region \(n_i\ge1\) also works on its two subregions.

The file \texttt{crossing-duals.json} supplies a pair \((y,w)\) for
each of the 66 tables. The programs \texttt{crossing\_certificate.py}
and \texttt{unrestricted\_check.py} both check the inequalities by
integer arithmetic. The first verifier can use the unsplit region
for a repeatable coordinate. The second uses the expansion above
throughout.
With the additional entry in the exceptional table, all 66 checks
succeed.

\Needspace{6\baselineskip}
The file \path{additional-crossings.json} gives nine certificates for
the three-weight cubic tables and 74 for the 75 real quartic tables.
One quartic admits two choices of its real root \(a\). Its equation is
\(a^4+a^3+a^2-3a+1=0\), and the two new weights are \(a^2\) and
\(1-a^2-a^3\). Both choices give the same row equations because equality
of two row weights is checked modulo the same irreducible polynomial.
One certificate therefore serves both. The independent verifier checks
all 83 certificates by the same integer inequalities, allowing
unbounded difference multiplicities.

\subsection{The exceptional table and the fairness conclusion}

For the cubic table requiring the extra entry in \(R\), the weights satisfy
\[
 a^3-a^2+2a-1=0,\qquad b=1-a,\qquad c=ab,\qquad d=1-c .
\]
The cubic gives \(ad=b\) and \(e:=ac=1-2b\). The numbers \(1,b,c\)
are linearly independent over \(\mathbb Q\), since \(c=a-a^2\) and
\(a\) has degree three. Aggregate the cells of a nonunit row by
numerical weight, writing \(n_v\) for the number of entries of weight
\(v\). In the basis \(1,b,c\), equality of its total to \(1\) gives
\[
 n_a+n_d+n_e=1,\qquad n_b=n_a+2n_e,\qquad n_c=n_d .
\]
Thus the only nonunit weight lists, of any length, are
\(\{a,b\},\{c,d\},\{b,b,e\}\). Keeping track again of which cells
carry the equal weights gives, coefficient by coefficient,
\[
             UJ=UH+FG,\qquad UG+FJ=FV+2FH .
\]
For example \(d\) occurs only in \(UJ\), whereas \(c\) occurs in
both \(UH\) and \(FG\).

Put \(D_0=J-H\), \(P=V+2H-J\), and \(t=U/F\). The two polynomial
identities give \(tD_0=G\) and \(tG=P\). On the unit circle use the
inner product with normalized Lebesgue measure. Because \(V,H,J\)
have pairwise disjoint supports, Parseval gives
\(\langle D_0,P\rangle=-2H(1)-J(1)\). Using \(tG=P\) in this
inner product and applying Cauchy--Schwarz gives
\[
 2H(1)+J(1)
    =|\langle D_0,tG\rangle|
    \le \|\overline t D_0\|_2\,\|G\|_2
    =\|G\|_2^2=G(1).
\]
Indeed \(|\overline t D_0|=|tD_0|=|G|\) off the finitely many zeros
of \(F\) on the circle. At \(z=1\) the first identity gives
\(G(1)=t(1)(J(1)-H(1))\), with both factors on the right positive.
Since \(G(1)\ge J(1)+2H(1)>J(1)-H(1)\), it follows that \(U(1)>F(1)\).
The total \(UG\) count minus the total \(FG\) count is
\((U(1)-F(1))G(1)>0\), as required.

\begin{proof}[Proof of Theorem~\ref{thm:four}]
An unfair pair satisfying the hypotheses would give a table in the
last column of the enumeration. Each has a certificate.
Summing~\eqref{eq:four-cert} over its sums gives a
positive value. Summing the same functional on the crossed difference
vectors gives a nonpositive value. Equation~\eqref{eq:four-cross}
equates the two. Hence both dice are fair.
\end{proof}

\begin{proposition}\label{prop:four-unbounded-tables}
Of the 159 admissible four-weight cubic tables, at least 123 are
impossible even with unrestricted numbers of
representations of both sums and differences.
\end{proposition}

\begin{proof}
Fix one of the 159 tables. For each nonunit cell let \(v_i\) be its
integer coordinate vector in \(1,a,a^2\). A nonunit row of arbitrary
length satisfies \(\sum_i n_i v_i=(1,0,0)\), \(n_i\ge0\).
Rational isolation of \(a\) gives a positive rational lower bound
\(L_i\) for each cell's weight, so \(n_i\le\lfloor 1/L_i\rfloor\).
The weights \(b=1-a\), \(a\), and \(ab=a-a^2\) span the cubic
field over \(\mathbb Q\), so three independent columns are always
available. Enumerate four counts up to their bounds and solve for
the other three using Cramer's rule, keeping
nonnegative integral solutions. Together with the unit singleton
this gives every sum row for the specified table.

With these complete lists, 33 tables omit a required cell and 10
further tables omit the required row at \(2f\). For 80 additional
tables the integer vectors in \texttt{unrestricted-duals.json}
satisfy~\eqref{eq:four-cert} and the difference inequalities with
these same complete lists. The programs \texttt{full\_rows.py} and
\texttt{unrestricted\_check.py} implement the enumeration and the
checks. This gives \(33+10+80=123\) distinct exclusions.
\end{proof}

The test leaves 36 of these specified tables undecided. Other cubic
weight tables can arise when a new second-die weight first occurs
in a longer sum row or when a longer row first forces a nonzero
polynomial relation.

\section{Verification}\label{sec:verification}
Extract the version~1 verification archive (\mbox{\href{letac-dice-checks-v1.zip}{local ZIP}} or \mbox{\href{https://github.com/twinheterodox/combinatorics-and-probability/blob/main/letac-dice-and-representations/output/pdf/letac-dice-checks-v1.zip?raw=true}{GitHub download}}). It contains the programs and all integer certificates. From the directory containing \texttt{checks/}, run \mbox{\texttt{python3 checks/verify.py}} with SymPy installed.

The program reconstructs the admissible weight tables and checks the crossing inequalities. Independent Codex reviews of the December 10, 2026 draft covered the proofs and their exposition. One audit reproduced the cubic counts \(159,75,66\) and supplied the additional cubic and quartic certificates. An independent checker in the final audit verified all 150 surviving tables for Theorem~\ref{thm:four} with 149 certificates. Two real roots of one quartic share a certificate. The checker also reproduced the 123 exclusions in Proposition~\ref{prop:four-unbounded-tables}. The totally real fairness theorem is an external input.

\end{document}